\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathtools,amssymb,newtxtext,newtxmath}
\usepackage[centering,width=155mm,height=239mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,unicode,bookmarksnumbered]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{prop}[thm]{Proposition}
\newtheorem{inputthm}[thm]{Arithmetic input}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\dl}{\mathrm d\log}

\numberwithin{equation}{section}
\makeatletter
\def\ps@articleheads{%
  \let\@oddfoot\@empty\let\@evenfoot\@empty
  \def\@oddhead{\small\hfil\textsc{Near-quadratic expansion on a single set}\hfil\llap{\thepage}}%
  \let\@evenhead\@oddhead}
\makeatother
\title{Near-quadratic polynomial expansion on a single set\\
and sums of rational squares}
\date{December 15, 2026}
\thanks{Research draft developed with OpenAI Codex. The results in Section~1 have been verified in Lean 4.34.1. Section~7 describes the formal proof. This draft has not been peer reviewed.}
\hypersetup{pdftitle={Near-quadratic polynomial expansion on a single set and sums of rational squares}}
\begin{document}
\begin{abstract}
We give a proof of a near-quadratic strengthening of Solymosi's conjecture
over the rationals using uniform Bombieri--Lang. Outside polynomials in
a linear form or in a product of shifted powers, a polynomial of bounded
degree takes \(\gg_\eps n^{2-\eps}\) values on \(A\times A\), uniformly
over number fields of bounded degree. This implies Ruzsa's conjecture on
sumsets of squares. For two independently chosen sets the proposed
strengthening fails even for \(X^2+Y\) on integer inputs. We give examples
with \(O(n^{7/4})\) values.
\end{abstract}
\maketitle

\section{Statements and the two-set obstruction}

Write \(F(A,B)=\{F(a,b):a\in A,\ b\in B\}\). Fix positive integers
\(d,\ell\), a number field \(K\subset\C\) with \([K:\Q]\le\ell\), and
\(\eps>0\). All sets below have size \(n\ge1\) unless specified otherwise.
For \(F\in\C[X,Y]\) consider the two forms
\begin{equation}\label{exception}
             G(aX+bY),\qquad
             G\big((X+a)^\alpha(Y+b)^\beta\big),
\end{equation}
where \(G\in\C[T]\), \(a,b\in\C\), and \(\alpha,\beta\) are positive
integers. Constants and polynomials in just one variable are included.

\begin{thm}\label{diag}
If \(\deg F\le d\) and \(F\) has neither form in \eqref{exception}, then
\begin{equation}\label{bound}
                 |F(A,A)|\gg_{d,\ell,\eps}n^{2-\eps}
                 \qquad (A\subset K).
\end{equation}
For \(F\in K[X,Y]\) the two forms can equivalently be tested over \(K\).
\end{thm}

For \(K=\Q\) this gives every exponent \(1+c\) with \(0<c<1\) in
de Zeeuw's formulation \cite[Conjecture 4.7]{dZ}. Solymosi's original
question \cite[Definition 1 and (2)]{Sol} allows two different sets and
asks for a classification of linear-size images. The next result records
which parts of our argument still give near-quadratic growth on two sets.

\begin{thm}\label{two}
Let \(A,B\subset K\) and let \(u,v\in\C[T]\) be nonconstant of degrees
at most \(d\). Then
\begin{align}
 |u(A)+v(B)|&\gg_{d,\ell,\eps}n^{2-\eps}
        &&\text{if both degrees are at least two}, \label{add}\\
 |u(A)v(B)|&\gg_{d,\ell,\eps}n^{2-\eps}
        &&\text{if one factor has at least two distinct roots}.\label{prod}
\end{align}
\end{thm}

In particular, for \(E\) a set of \(n\) squares in \(K\), choosing one
square root of each element and taking \(u=v=T^2\) gives
\begin{equation}\label{ruzsa}
                       |E+E|\gg_{\ell,\eps} n^{2-\eps}.
\end{equation}
This includes Ruzsa's conjecture for integer squares
\cite[Conjecture 5]{CG}. The same bound holds for \(|E-E|\) by changing
the sign of \(v\). These are bounds for the sizes of the images. A bound
of \(O_\eps(n^{2+\eps})\) for the additive energy is a separate question.

\begin{prop}\label{example}
For the fixed polynomial \(F=X^2+Y\), there exist arbitrarily large
\(n\) and sets \(A,B\subset\Z\) of size \(n\) with
\(|F(A,B)|\ll n^{7/4}\). This \(F\) has neither form in \eqref{exception}.
\end{prop}

\begin{proof}
For an integer \(D\ge2\) take the reduced fractions
\(R=\{a/q:1\le a\le q\le D,\ \gcd(a,q)=1\}\). Set
\[
 A_0=\{0,\ldots,D^2-1\}+R,\quad n=|A_0|,\quad B_0=\{1,\ldots,n\}.
\]
At most \(D^2\sum_{j\ge2}j^{-2}<3D^2/4\) pairs in \(\{1,\ldots,D\}^2\)
are not coprime. By symmetry \(|R|\ge D^2/8\). Since \(R\subset(0,1]\),
the translates are disjoint and \(D^4/8\le n=D^2|R|\le D^4\).
All values \(x^2+y\) lie in \((0,D^4+n]\). For a fixed denominator \(q\)
of \(x\), their fractional parts have at most \(q^2\) possibilities. Thus
\[
      |F(A_0,B_0)|\le (D^4+n+1)\sum_{q\le D}q^2
                   \ll D^7\ll n^{7/4}.
\]
With \(L=\operatorname{lcm}(1,\ldots,D)\), take \(A=LA_0,\ B=L^2 B_0\).
The image is multiplied by \(L^2\). Finally the ratio \(F_X/F_Y=2X\)
is nonconstant, excluding a linear form, and the top part \(X^2\)
is not a mixed monomial, excluding the second form.
\end{proof}

In contrast, Theorem~\ref{diag} applies to \(X^2+Y\) on \(A\times A\).
Its proof uses the freedom to pass the second coordinate of one pair
into the first coordinate of the next pair. Proposition~\ref{example}
also explains why this does not conflict with the two-set
Elekes--R\'onyai theorem \cite{Sun}, which excludes all polynomials
\(G(u(X)+v(Y))\) and \(G(u(X)v(Y))\).

We use the collision construction of \cite[\S\S2--4]{Sun}, based on
conditional resampling in \cite{AAC}. Two features are useful here.
The boundary is allowed to satisfy relations, and we estimate orders of
differential forms by eliminating variables twice, in opposite orders.
For products a separate construction reduces the boundary fiber to
multiplicative equations on a layered graph. We include the reduction
for general polynomials in Sections~5--6. The formal proof in Section~7
uses the main theorem of \cite{Sun} for that step.

\section{Uniformity and collisions}\label{sec:count}

The geometric arguments are in characteristic zero. A variety is of
general type if its smooth projective model has big canonical bundle.
We use the following arithmetic theorem of Alp\"oge, Anonymous and
Claude, in the form of \cite[\S2]{Sun}.

\begin{inputthm}[Uniform Bombieri--Lang {\cite{UBL}}]\label{ubl}
For fixed ambient dimension, equation degree bound and \(\ell\), there
is \(M\) such that the \(K\)-coordinate points of any affine complex
algebraic set of this complexity are covered by at most \(M\) irreducible
closed subvarieties of it, each cut out in degrees at most \(M\).
None of the positive-dimensional members is of general type.
\end{inputthm}

Here a \(K\)-coordinate point has all its coordinates in \(K\), even
if the equations have complex coefficients. In the formal statement use
\texttt{UniformPoints.PointBounds.Lang} with empty transcendence set.
A positive-dimensional variety of general type dominates itself in that
statement by taking the coordinate generators of its function field.
Indeed, choose pluricanonical sections whose ratios contain a
transcendence basis. At the center of any discrete valuation on a smooth
projective model, a local frame of differentials expresses these sections
as regular coefficients times a power of a local volume form, exactly
the required determinant condition.

\begin{lem}[Relative bound {\cite[\S2]{Sun}}]\label{relative}
Let \(Y\subset S\times\A^a\) be integral and closed, dominant over an
integral affine complex variety \(S\). Suppose every component of its
geometric generic fiber is of general type. There is a proper closed
\(Z\subsetneq Y\) such that, outside \(Z\), each fiber contains at most
\(O_{Y,S,\ell}(1)\) points with the last \(a\) coordinates in \(K\).
\end{lem}

\begin{proof}
We recall the argument, following also the principle of
\cite[Lemma 2.3]{DW}. Apply Input~\ref{ubl} fiber by fiber. If the
positive-dimensional covering varieties were dense in total, parameterize
them by lists of bounded-degree equations (one may pad a basis of their
span with zeros). In the closure of triples consisting of a base
point, an equation list and a point on the corresponding variety, take
a component dominating \(Y\). Let \(T\) be the closure of its projection
to the first two entries. The chosen triples are dense on this component.

Over \(k=\overline{\C(S)}\), and a finitely generated field \(L/k\)
obtained by adjoining the generic list in a common overfield, the list
defines a geometrically integral positive-dimensional reduced variety
\(W\) contained in \(V_L\) for a geometric generic component \(V\) of
\(Y/S\). The generic triple gives a point of \(W\) generic in \(V\)
over \(k\). Indeed, containment and dimension can be tested on a dense
open by constructibility. A splitting of the generic zero set into two
proper closed sets would be defined over a finite extension of the
parameter field and would persist on an open of a finite cover, contrary
to the dense irreducible samples. Dominance over \(Y\) gives the
genericity assertion.

For clarity, take smooth projective models and resolve the rational
map to get \(e:\widetilde W\to\widetilde V_L\), generically an immersion.
The induced map to \(\widetilde V\) over \(k\) is dominant. Put
\(b=\dim V,\ c=\dim W\). Pullback of absolute \(b\)-forms over \(k\)
and passage to the quotient with \(c\) relative differentials gives a
nonzero map
\[
 e^*\omega_{\widetilde V_L/L}\longrightarrow
       \bigwedge^{b-c}\Omega^1_{L/k}\otimes_L\omega_{\widetilde W/L}.
\]
It is nonzero because the absolute rank is \(b\) and the relative rank
is \(c\). Contract with an \(L\)-linear functional keeping the map
nonzero. A generically immersive pluricanonical system on
\(\widetilde V\) now restricts, by taking tensor powers of this map,
to sections of full relative rank on \(\widetilde W\). Their ratios
are unchanged. Hence \(W\) is of general type.

This last conclusion persists on an open of a generically finite
cover of \(T\). Indeed, spread out the smooth projective model,
birational charts, sections and one nonzero differential minor, all
defined over a finite extension of \(\C(T)\). Shrink so the model has
smooth geometrically integral fibers, the charts and nonvanishing locus
are nonempty, and the identities on the charts hold. For reduced zero
sets one can spread generators of the radical and both ideal inclusions
up to powers. On the dense irreducible samples the charts are then
dense. This contradicts the choice of the covering varieties. Their
positive-dimensional union is therefore contained in a proper closed
set, and the remaining points are uniformly bounded.
\end{proof}

\subsection{The counting rule}
A network begins with fresh variables, possibly introduced in stages.
A gate takes two available variables and replaces them by two new
ones with the same value of its polynomial \(h\). Each variable can be
consumed only once. A variable belongs to a specified input set.
A gate preserves the two sets of its input pair in the corresponding
output slots. Variables from a common set can later be used in either
position. We use \(m\) gates and \(P\) fresh variables, all consumed.
The \(P\) fresh variables and the \(P\) final unused outputs form the
boundary. The whole history has \(2m+P\) coordinates.

\begin{lem}[Counting rule]\label{count}
Suppose along a sequence with \(n\to\infty\) the input sets have sizes
between \(c n\) and \(n\), for fixed \(c>0\), and each gate polynomial
has bounded degree and image size at most \(n^{2-\eta}\) on its input
pair of sets, with \(\eta>0\). Allow the coefficients to vary. Assume
the following conditions for a fixed network.
\begin{itemize}
\item Over the geometric generic coefficients of the sequence the
history is integral of dimension \(P+m\), with the fresh variables and
one specified output per gate algebraically independent. We may work
on a dense open chart containing all sampled histories.
\item Over the closure of the boundary image every geometric generic
fiber component is of general type. The histories on the chart can be
recovered from the boundary and specified internal coordinates lying
in \(K\), by a regular isomorphism onto a locally closed family.
\item Away from at most \(O(1)\) exceptional levels, fixing the specified
output of a gate leaves \(O(1)\) possibilities for the other output.
Each exceptional level has \(O(n)\) input pairs.
\end{itemize}
Then \(m\eta/2\le P\).
\end{lem}

\begin{proof}
After passing to a subsequence take a minimal Zariski closure \(T\)
of the coefficient vectors. It is irreducible and each proper closed
subset contains only finitely many sequence terms. This explains the
generic coefficients in the statement. All algebraic conditions on
degrees, decompositions of bounded degrees and numbers of distinct
roots used below are constructible, so they persist at this generic
point. We take the closure of the family over \(T\), keeping the unique
component dominating \(T\), and shrink \(T\) to avoid the others.
Apply Lemma~\ref{relative} to the closure in the indicated coordinates,
with base the closure of the image of the coefficients and boundary.
Taking closures does not change the generic birational types. We get a
fixed proper closed exception in the history and a uniform bound on
the number of histories per boundary outside it. In particular the
boundary coordinates themselves may be complex.

Choose fresh variables independently and uniformly. At each gate
resample uniformly on the level of the current pair within its product
of sets. The new pair has the uniform product distribution after
averaging over the old one. All available variables thus remain
independent and uniform at every step. The probability of seeing a
level of size less than \(n^{\eta/2}\) at a gate is \(O(n^{-\eta/2})\),
by summing over levels. The exceptional levels add \(O(1/n)\).
On all other steps, conditionally on the past, each atom of the
specified output has probability \(O(n^{-\eta/2})\).

The fixed closed exception projects to a proper closed subset after
taking closure in \(T\times\A^{P+m}\) in the free coordinates, by
dimension. A nonzero polynomial cutting out a superset there remains
nonzero in the free coordinates for all sufficiently late terms.
Its vanishing has probability \(o(1)\). Induct on the last free
coordinate in sampling order, first excluding the vanishing of the
leading coefficient and then using the conditional atom bound and the
univariate root bound. The finitely many bad-step events cost \(o(1)\)
in total.

Consequently a set of histories of probability \(1-o(1)\) has at most
\(O(n^{2P})\) members, while each has probability at most
\(c^{-P}n^{-P-m\eta/2}\). This yields the assertion.
\end{proof}

\subsection{Two geometric conventions}
If all gate polynomials have geometrically integral generic levels,
the full history with unrestricted variables is integral. Indeed, a
nonconstant polynomial map \(\A^2\to\A^1\) is flat by torsion-freeness
over a principal ideal domain. The current available coordinates are
dominant onto their affine space, since outputs can copy inputs.
The next level is therefore transcendental over the constants. Flatness
embeds the next ring into its localization over the previous fraction
field, a domain by geometric integrality. At each step either output
is transcendental over the previous history when the polynomial depends
on both variables. This proves the first condition in Lemma~\ref{count}.
The last condition follows by considering coefficients in the other
variable. A nonzero coefficient of a positive power has boundedly many
roots in the specified variable, and a nonconstant bivariate polynomial
takes any fixed value on \(O_d(n)\) grid pairs.

On a smooth complete-intersection chart with equations \(F_j=0\) we use
the rational top form
\[
             \Omega=\frac{\bigwedge_z\dd z}{\bigwedge_j\dd F_j}.
\]
This denotes the residue, given up to sign by the wedge of free
coordinate differentials divided by the Jacobian minor of the eliminated
variables. We test a pluricanonical form \(\Psi\) on a smooth projective
model over the boundary image. We only need prime divisors dominating
that image. If \(\Psi\) is regular there and vanishes at every pole of
some functions generating a field of full relative transcendence degree,
the geometric generic fiber components are of general type. Indeed,
one high tensor power and its products by these functions are regular
over a shrunk base, since only finitely many divisors need attention.
Divide by the corresponding power of a base volume form and restrict
to the smooth generic fiber. The section ratios give a generically
finite map. The same argument works directly on each geometric generic
component. These constructions may be made over \(\C\) by embedding the
algebraic closure of a finitely generated field of definition into \(\C\).

\section{Paths and two eliminations}\label{sec:paths}

We describe the path construction of \cite[\S4]{Sun}. It will serve
both for sums and for a degeneration in Section~\ref{sec:mixed}.
Choose an even \(k\ge6\) and \(s=k+1\). In each block \(1\le j<k\)
place \(s\) disjoint paths with vertex positions \(0,\ldots,k\), indexed
by \(z\in\Z/s\Z\). The slot at position \(i\) is the ordered pair of
vertices at \(i-1,i\). For
\[
     0\le j<k,\qquad 1\le i\le k,\qquad j\equiv i\pmod2
\]
pair slot \(i\) of path \((j,z)\) with slot \(i\) of \((j+1,z+i)\)
by a gate. In blocks \(0,k\) each slot used is a separate one-edge
path with the stated position labels. Two paths are paired at most
once, since the shifts are distinct modulo \(s\).

Process interfaces in increasing order of \(j\), taking inputs in block
\(j\) and outputs in \(j+1\). At each interface its slots on either side
are disjoint. Within a full path each interior vertex is produced once
and used once. Endpoints are precisely the boundary, introduced when
needed or retained as final outputs. Thus
\begin{equation}\label{size}
                m=k^2s/2,\qquad P=(2k-1)s .
\end{equation}
In particular \(m/P\) is arbitrarily large. The reverse order also
defines a network with the same equations.

\subsection{Orders of the residue}
In this section the slot value is \(p_i(S)+q_i(T)\) on the two
successive coordinates \(S,T\). The gate equations are differences
of paired slot values. The two polynomials in each slot are nonconstant.
Their sum has geometrically integral generic level by Stein's theorem
\cite[\S1.1]{BDN}, since a nonlinear outer factor would force a common
nonconstant factor of the two coprime partial derivatives.

Let \(\nu\) be the order at a divisor dominating the boundary image,
with the coefficients fixed. For each vertex variable \(z\) put
\[
 w_z=\begin{cases}
      -\nu(z)&\text{if \(z\) has a pole},\\
      -\nu(z-a)&\text{if its residue is a finite critical point \(a\)
        of a polynomial applied to \(z\)},\\
      0&\text{otherwise}.
     \end{cases}
\]
Critical points here are taken over the algebraically closed coefficient
field. Every endpoint has weight zero, since each individual boundary
coordinate is transcendental before fixing the boundary. In a slot
where \(p\) is applied to \(z\), put
\[
                      M_p(z)=w_z-\nu(p'(z)).
\]
At a pole this is \((\deg p) w_z\), and near \(a\) it is \(e w_z\) for
\(e=\ord_a(p-p(a))\), including \(e=1\). In all other cases it is zero.

\begin{lem}\label{elim}
For the residue of the full history, with all vertices included,
\begin{equation}\label{wedge}
  2\nu(\Omega)\ \ge\
   -2-2\sum_z w_z+
   \sum_{\text{slots }(S,T)}
      \max\{M_{p_i}(S),M_{q_i}(T)\}.
\end{equation}
\end{lem}

\begin{proof}
In forward order eliminate at each gate the output variable \(z\)
maximizing \(M_p(z)\) in that output slot. The minor is triangular,
with diagonal entries \(\pm p'(z)\). For the remaining variables the
wedge of their differentials has order at least
\(-1-\sum_{\rm free}w_z\). Indeed, for nonzero weights write
\(\dd z=(z-a)\dl(z-a)\), taking \(a=0\) at poles. Logarithmic
differentials have at worst one common simple pole in a wedge, since
for a uniformizer \(\tau\) each is a multiple of \(\dd\tau/\tau\)
plus a regular differential. Variables of weight zero are regular.
After dividing by the minor the bound is
\(-1-\sum_z w_z+\sum_{\rm eliminated} M_p(z)\).
Reverse the network and repeat. Each slot was an output in exactly
one of these orders. Adding the two inequalities proves \eqref{wedge}.
\end{proof}

For any polynomial \(p\) of degree at least two put
\(L_p=p'/\rad(p')\), where the radical is the monic squarefree part.
In either application below, each interior vertex has just one nonlinear polynomial
\(p\) applied to it, possibly in both slots containing it. Then
\begin{equation}\label{multiplier}
                 \nu(L_p(z))\ge 2w_z-M_p(z).
\end{equation}
At infinity this uses \(\deg L_p\le\deg p-2\). At a critical residue
\(a\) of index \(e\) we have
\(\nu(L_p(z))=(e-2)\nu(z-a)\).

\subsection{Two nonlinear summands}
Give successive positions alternating types \(X,Y\) and use
\(u(X)+v(Y)\) on every slot in the corresponding order, with both
degrees at least two. Each interior vertex \(z\) sees the same
polynomial \(p_z\) on both sides. Put \(M_z=M_{p_z}(z)\) and
\(\Theta=\Omega^{\otimes2}\prod_{z\ {\rm interior}} L_{p_z}(z)\).
By \eqref{wedge} and \eqref{multiplier},
\[
          \nu(\Theta)+2\ge
            \frac12\sum_{\text{slots }(S,T)}|M_S-M_T|.
\]
This follows by writing the maximum as half the sum plus half the
absolute difference. Each interior vertex occurs twice.

Along a path the integer weights \(M_z\) start and end at zero, and
each nonzero weight has absolute value at least two. A path containing
one contributes at least two to the right side. If any coordinate has
a pole, take its first occurrence along such a path. Its preceding
coordinate is finite, so the slot value has a pole. The paired slot on
another path must contain a pole as well. Thus the right side is at least
four. If all weights are zero, the coordinates are finite and the slot
derivatives are units, so the triangular residue formula gives regularity
directly. This proves general type by the criterion in Section~\ref{sec:count}.
It applies over the actual boundary image, allowing the relation from
summing all gate equations.

\subsection{One linear summand}\label{sec:one}
Now use \(S+q_i(T)\) at every position, with \(\deg q_i\ge2\).
Each interior vertex \(T\) occurs exactly once as the second member
of a slot. Take
\(\Theta=\Omega^{\otimes2}\prod_{\text{slots }(S,T)}L_{q_i}(T)\).
Boundary multipliers have order zero. The linear polynomial in the
first position has \(M=w_S\), and \eqref{wedge}--\eqref{multiplier}
give
\begin{equation}\label{D}
       \nu(\Theta)+2\ge D,\qquad
       D=\sum_{\text{slots }(S,T)}(w_S-M_{q_i}(T))_+ ,
       \qquad x_+=\max(x,0).
\end{equation}
Indeed \(\sum_T w_T=\sum_z w_z\) over these slots. Each path with a
positive weight contributes at least one at its last transition from
positive to nonpositive weight. A path with a negative weight
contributes at least two more at its first negative entry. These
contributions add even on the same transition.

If there is a pole, take the smallest position with a positive weight.
The paired slot must also have positive second weight, since both first
weights are nonpositive. If \(D\le2\), only these two paths have poles
and there are no negative weights. At the slot immediately after a
positive weight of largest position, both second coordinates are finite.
The first coordinates must both have poles. This would pair the same
two paths twice. Thus \(D\ge3\) whenever there is a pole. With no poles
the presence of a negative weight gives \(D\ge2\), and if all weights
vanish regularity follows by eliminating the linear variable in each
output. This again proves general type.

For \(aX+b+v(Y)\) with \(a\ne0\), take \(q_i=v/a\) after translating
and scaling the values. All positions use the same set \(A\), since
an interior vertex changes its role from second to first. This is the
step unavailable for two arbitrary sets. In both applications all
internal coordinates belong to \(K\) and we count the entire internal
tuple in Lemma~\ref{relative}. In either case a
failure of the desired estimate gives a sequence with image size at
most \(n^{2-\eta}\) for some \(\eta>0\). Taking \(k\) in \eqref{size}
large enough contradicts Lemma~\ref{count}. This proves \eqref{add}
and the diagonal estimate for sums with precisely one nonlinear summand.

\section{Products and a layered graph}\label{sec:product}

Assume \(u\) has \(s_0\ge2\) distinct roots. Remove the roots of \(u\)
from \(A\) and replace \(B\) by \(v(B)\setminus\{0\}\). For sufficiently
large \(n\) both resulting sets have size \(\gg_d n\). We prove
\eqref{prod} using gates with
\[
                       h(x,y)=u(x)y,\qquad u(x)y\ne0.
\]
The second set may now lie in \(\C\). We will only count internal
\(x\)-coordinates arithmetically. Given the inputs and any \(x\)-output
off the roots, the \(y\)-output is forced by
\[
              y_{\rm out}=y_{\rm in}u(x_{\rm in})/u(x_{\rm out}).
\]
The total history on this chart is therefore integral with exactly the
free coordinates in Lemma~\ref{count}, even when \(u\) is a perfect power.

\subsection{Construction and boundary}
Take \(k\ge3\) layers with \(k\) vertices each. At each vertex put a
chain of \(k\) gates with successive \(y\)-coordinates, starting with
a fresh \(y\) and retaining the final \(y\). Use \(k^2\) paths of
\(x\)-coordinates indexed by \((a,b)\in\{1,\ldots,k\}^2\). The path
visits vertex \(a\) in each odd layer and vertex \(b\) in each even
layer. At a vertex process the visiting paths in any fixed order,
using each once in the chain. Process the layers in order. Thus
\(m=k^3\), \(P=2k^2\). The internal \(x\)'s correspond to the edges
\(e\) of a graph \(\Gamma\), directed towards the next layer.
Consecutive layers form a complete bipartite graph with no parallel
edges. This simplicity will matter for poles.

Let \(V,E\) be the vertex and edge sets of \(\Gamma\). At vertex \(w\)
multiply the gate equations along the chain. Put
\begin{equation}\label{C}
 C_w(x)=\frac{\prod_{e\ {\rm out\ of}\ w}u(x_e)}
                {\prod_{e\ {\rm into}\ w}u(x_e)}
       = c_w,\qquad
 c_w=\frac{y_{\rm start}}{y_{\rm end}}\,
     \frac{\prod_{\rm exterior\ inputs}u(x)}
          {\prod_{\rm exterior\ outputs}u(x)} .
\end{equation}
The products on the left use only internal edges. Conversely the
boundary and a solution of \eqref{C} recover all intermediate
\(y\)'s by the recursion. This is an isomorphism on the indicated
open chart. In particular, after fixing the boundary we need only
the \(x_e\)'s in \(K\).

The only relation on the \(c_w\)'s is \(\prod_w c_w=1\). Indeed, take
arbitrary nonzero edge values \(t_e=u(x_e)\) off a spanning tree
and solve uniquely for the remaining \(t_e\)'s by successively
removing leaves. Each value lifts to an \(x_e\) over the algebraic
closure. With exterior \(x\)'s and starting \(y\)'s fixed, the final
\(y\)'s are equivalent to the \(c_w\)'s by \eqref{C}. In particular
on the generic boundary
\begin{equation}\label{cut}
             \prod_{w\in J}c_w
        \quad\text{is nonconstant over the coefficient field for }
                  \varnothing\ne J\subsetneq V .
\end{equation}

\subsection{A form on every component}
Pass to the algebraic closure of the generic boundary field. The
equations on \(t_e\) give a torus translate of dimension
\(|E|-|V|+1\) by the tree calculation. The equations \(u(x_e)=t_e\)
give a finite flat cover, so every component dominates this translate.
Each edge lies in a cycle, hence each \(t_e\) is nonconstant on it.
The cover is generically \'etale. Write
\[
             R=\rad(u),\qquad W=R\,u'/u.
\]
The polynomial \(W\) has degree \(s_0-1\) and is nonzero at every
root of \(u\), including the multiple roots. On a component take the
rational top form
\begin{equation}\label{omega-prod}
     \omega=\frac{\bigwedge_{e\in E}(\dd x_e/R(x_e))}
                    {\bigwedge_{w\ne w_0}\dl C_w}
       =\pm\prod_{e\in T}\frac1{W(x_e)}
                       \bigwedge_{e\notin T}\frac{\dd x_e}{R(x_e)} .
\end{equation}
Here \(w_0\) is fixed and \(T\) is any spanning tree. The quotient
denotes a residue on \eqref{C}. The reduced incidence matrix on a
tree has determinant \(\pm1\), by leaf removal, giving the equality.

Consider a divisorial valuation \(\nu\) on a smooth projective model
of this component. Delete edges where \(x_e\) specializes to a zero of
\(W\). The remaining graph is connected. Otherwise multiply \eqref{C}
over a component of the remaining graph. Every crossing edge specializes
to a fixed nonzero finite value of \(u\), contradicting \eqref{cut}
after taking residues, since the valuation is trivial on the boundary
field. Choose \(T\) in the remaining graph.

For a pole of \(x_e\) of order \(p_e\), the tree factor \(1/W(x_e)\)
has order \((s_0-1)p_e\). Off the tree, the same contribution results
by writing \(\dd x_e/R(x_e)=(x_e/R(x_e))\dl x_e\).
Near a root \(a\) of \(u\), the off-tree factor is a unit times
\(\dl(x_e-a)\). All other factors are regular. A wedge loses at most
one order to logarithmic poles, giving
\begin{equation}\label{prod-order}
              \nu(\omega)\ \ge\
          (s_0-1)\sum_e\max(0,-\nu(x_e))-1.
\end{equation}

To see that this suffices, the integers \(b_e=\nu(u(x_e))\) have
zero divergence by \eqref{C}. Across every interface their sum is
zero, by summing over all preceding layers. Negative entries occur
precisely at poles. If there are none, every \(b_e=0\), so no root is
approached and the form is regular directly. If there were just one
negative entry, all other interfaces would be identically zero. On its
interface the matrix \((b_e)\) would have zero row and column sums.
Any positive entry would have to share both endpoints of the negative
one, impossible since the graph is simple. There are therefore at
least two poles whenever there is one. By \eqref{prod-order} the form
then vanishes, even for \(s_0=2\).

The functions \(x_e\) generate the component's function field, so it
is of general type. Taking \(k>4/\eta\) in Lemma~\ref{count} proves
\eqref{prod} and completes Theorem~\ref{two}.

\section{A mixed factor of a reduced partial derivative}\label{sec:mixed}

Call an irreducible polynomial mixed if it depends on both variables.
For this section \(h(S,T)\) depends on both variables and has geometrically
integral generic level. Suppose the numerator of \(h_T/h_S\) in lowest
terms has a mixed factor. We give the diagonal version of the argument
of \cite[\S4]{Sun}. Having a single input set allows us to use the same
orientation at every step.

\begin{prop}\label{mixed}
With this hypothesis on the geometric generic \(h\), the path network
with slot polynomial \(h(S,T)\) at every position has dominant boundary
map and all geometric generic boundary components are of general type.
\end{prop}

\begin{proof}
Let \(g\) be the mixed factor. If \(g\) divides both partials then \(h\)
is constant on the curve \(g=0\), by vanishing of its differential
in characteristic zero. Writing \(h-c=g^a b\), \(g\nmid b\), gives
order \(a-1\) in both partials since neither partial of \(g\) is zero
modulo \(g\). Thus our surviving factor has \(h_T=0\), \(h_S\ne0\)
at a general point of the curve.

Choose \(a_0\) transcendental over a finitely generated field of
definition and then \(a_i\) with \(g(a_{i-1},a_i)=0\), for
\(1\le i\le k\). Both coordinate maps of this curve are dominant, so
each pair is generic and each \(a_i\) transcendental over that field.
Set
\[
  r_i=\ord_{T=a_i}\big(h(a_{i-1},T)-h(a_{i-1},a_i)\big)\ge2,\qquad
  w_k=1,\quad w_{i-1}=r_iw_i.
\]
The orders are finite since the first coordinate is generic. Replace
each variable at position \(i\), endpoints included, by
\(a_i+\lambda_i t^{w_i}z\). The lowest nonconstant terms of a slot
at position \(i\) have weight \(w_{i-1}\) and are nonzero multiples
of \(S\) and \(T^{r_i}\). Starting from \(\lambda_0=1\), choose the
nonzero \(\lambda_i\) successively to equalize these two coefficients.
Divide each gate difference by its common leading scalar and
\(t^{w_{i-1}}\). At \(t=0\) the resulting equations are
\begin{equation}\label{limit}
                    A+U^{r_i}=B+V^{r_i}.
\end{equation}
Here \((A,U)\) and \((B,V)\) denote the paired slots. The special
history is integral by the gate argument in Section~\ref{sec:count}.
Section~\ref{sec:one} proves general type over its boundary image.

\smallskip
\noindent\emph{Full boundary rank.}
We show that the \(m\) rows of the special Jacobian remain independent
in the interior columns. Order the equations by position \(i\).
Start with the first coordinates of the paths, including the separate
one-edge paths. Each gate at position \(i\) introduces two coordinates
on \(U^{r_i}-V^{r_i}=B-A\) with \(B-A\ne0\) generically. Indeed the
preceding coordinates are independent starts or outputs of different
earlier gates, since two paths are never paired twice. More explicitly,
at each step the new curves are geometrically integral by Eisenstein
at a simple zero of \(V^{r_i}+B-A\). Each new coordinate is
transcendental over the previous field and different gates in the
same position give independent curves. Monicity in \(U\) permits
localization to the previous fraction field. This proves the induction.

Make the gates vertices of a graph, with an edge for each shared
interior coordinate. Forgetting the path index gives a graph covering
of the rectangle of indices \((j,i)\), \(0\le j<k,\ 1\le i\le k\),
\(j\equiv i\bmod 2\), with diagonal unit steps. Every admissible step
lifts uniquely by the matching rule. The base is connected, since one
can decrease \(j\) to zero and join consecutive even positions there
by two steps. It contains the cycle
\[
                (0,2),\ (1,1),\ (2,2),\ (1,3),\ (0,2).
\]
Every covering component thus contains a simple cycle.

In a nontrivial row dependence all multipliers on some connected
component are nonzero, since both entries at each shared column
are nonzero generically. Across a shared coordinate \(U\) at position
\(i\), the ratio of successive multipliers equals
\(\pm r_i U^{r_i-1}\) or its reciprocal. Multiply around a simple
cycle and take the largest shared position occurring. This imposes
a Laurent monomial relation on the new curves at that position over
the field of previous positions, with a nonzero exponent on each
used coordinate. On \(U^r-V^r=c\ne0\) no such nontrivial monomial
is constant, by considering points with \(U=0\) and with \(V=0\).
Independence of the curves gives a contradiction. This proves the
full rank assertion, hence dominance over the entire boundary space
for the special system.

\smallskip
\noindent\emph{Passage to the original equations.}
Choose the transformed boundary algebraically independent over the
field of definition of the deformation, now including the centers
and scales. At a general point of a special component with this
boundary the rank just proved makes the family smooth over the
parameter line. That component occurs in the closure of a component
dominating the line. For \(t\) transcendental over the deformation
data and the chosen transformed boundary, the original boundary
coordinates are still algebraically independent over the field with
\(t\) adjoined. This proves dominance for the original equations.

For the general-type assertion, compactify the dominating component
projectively over the curve and resolve while preserving the smooth
generic point of the chosen special component. Take Stein factorization
and the germ of the resulting smooth curve at the point below this
component. The family is projective with connected fibers and normal
total space. Takayama's lower semicontinuity theorem
\cite[Theorem 1.5(2) in the survey]{Tak} bounds each plurigenus of a
general fiber below by that of the chosen special component on a smooth
model. For each pluricanonical degree the general value equals the
geometric generic value by cohomology and base change on the smooth
open. Dimensions agree by full rank. Thus a geometric generic
component has general type, and the invertible changes of coordinates
identify it with a component for the original generic boundary after
field extension. Since the original total history is integral, its
geometric generic boundary components are conjugate. This proves the
claim for every component.
\end{proof}

\section{Completing the diagonal theorem}

We record a separation argument over an algebraically closed field
of characteristic zero. It allows us to apply the preceding sections
without any classification of low-genus curves.

\begin{lem}\label{separate}
If \(h\) depends on both variables and neither the numerator nor the
denominator of \(h_X/h_Y\) in lowest terms has a mixed factor, then
\(h=G(u(X)+v(Y))\) or \(h=G(u(X)v(Y))\) with nonconstant polynomials.
\end{lem}

\begin{proof}
There are nonzero rational functions \(a(X),b(Y)\) such that
\(D_X h=D_Y h\), where \(D_X=a(X)\partial_X\),
\(D_Y=b(Y)\partial_Y\). Write \(h=\sum_{i=1}^r p_i(X)q_i(Y)\) with
both lists linearly independent, by matrix rank factorization.
The identity of derivatives implies that the two spans are invariant
under their respective operators and the two matrices in these bases
are transposes. Indeed project either factor of the tensor identity
to the quotient by its span and use independence in the other factor.

If the restrictions are nilpotent, each is nonzero since \(h\)
depends on both variables. Its kernel consists of constants in the
span. Taking a penultimate vector in a longest nilpotent chain and
rescaling gives polynomials \(u,v\) with \(D_Xu=D_Yv=1\).
Every rational function killed by a power of \(D_X\) is a polynomial
in \(u\). Induct on the power, integrate the polynomial in \(u\)
representing its derivative, and subtract. The difference lies in the
kernel of \(D_X\) on the rational function field, hence is constant. Similarly on the other side, we get
\(h=H(u,v)\) with \(H_1=H_2\) for the two partials, which is the
additive case.

Otherwise let \(p\) be an eigenpolynomial of nonzero eigenvalue
\(\lambda\) and degree \(j\). Then \(a=\lambda p/p'\) has leading
behavior \((\lambda/j)X\) at infinity. On the invariant span the
operator preserves the degree filtration and acts on each nonzero
graded piece of degree \(i\) by \(\lambda i/j\). These pieces have
dimension one and the eigenvalues are distinct. In an eigenbasis
and the corresponding dual basis in the other span, \(h\) is a sum of
products of eigenpolynomials with matching eigenvalues.
For two nonconstant pairs with \(X\)-degrees \(i,j\), logarithmic
differentiation in both variables shows that the \(j\)-th power of
the first product is proportional to the \(i\)-th power of the second.
Their factor exponent vectors therefore lie on a common ray.
The primitive integral vector on this ray defines a product \(u(X)v(Y)\)
whose powers, up to scalars, give every term, including the constant
term if present.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{diag}]
Remove successive nonlinear outer polynomials to write \(F=P(h)\)
with \(h\) indecomposable. Each value of \(P\) has at most \(\deg P\)
preimages. Thus any sequence contradicting \eqref{bound} gives one for
\(h\) with image at most \(n^{2-\eta}\), say \(\eta=\eps/2\), after
discarding finitely many terms. We may assume \(0<\eps<1\).
Indecomposability gives geometrically integral generic level by
Stein's theorem. Both variables occur.

Pass to generic coefficients as in Lemma~\ref{count}. If a mixed
factor survives in the reduced ratio of partials, transpose if needed
and apply Proposition~\ref{mixed} and Lemma~\ref{count}, with \(k\)
large in \eqref{size}. Here all internal coordinates lie in \(K\).
Otherwise Lemma~\ref{separate} applies. The corresponding form persists
on a nonempty open of the coefficient locus by constructibility, since
all constituent degrees are bounded by \(d\). Thus we may use such a
representation on the sequence itself. In the additive case at least
one summand is nonlinear, and Section~\ref{sec:paths} gives the desired
bound. In the product case at least one factor has two distinct roots,
since over an algebraically closed field a nonconstant polynomial
with just one root is a scalar times a shifted power. Now apply
Section~\ref{sec:product}. Removing any further outer polynomial again
costs only a bounded factor. This proves \eqref{bound}.

Finally suppose \(F\in K[X,Y]\) depends on both variables. In the
linear-form case \(F_X/F_Y=a/b\) is a constant in \(K\), so after
normalization \(F=G_0((a/b)X+Y)\) with \(G_0(T)=F(0,T)\).
In the shifted-power case
\[
                  \frac{F_X}{F_Y}
               =\frac{\alpha(Y+b)}{\beta(X+a)} .
\]
The unique pole in \(X\) and zero in \(Y\) give \(a,b\in K\), by
uniqueness of the reduced fraction with monic denominator in \(X\).
In the translated variables the coefficients of \(G\) are coefficients
of distinct monomials of the translated \(F\), hence lie in \(K\).
Constants and one-variable polynomials are immediate.
\end{proof}

\section{Formal verification}\label{sec:lean}

The accompanying Lean files prove the statements of Section~1.
The file \texttt{Targets.lean} imports only Mathlib and spells out the
quantifiers, including the choice of the constant before the polynomial
and the number field. The main proof terms are in \texttt{Solymosi.lean}.
The formal proof uses the arithmetic theorem \cite{UBL} through the
checked proof of \texttt{w823025.w765667}. We describe its main
differences from the argument above.

\subsection{Reduction using Elekes--R\'onyai}
For the step covered by Sections~5--6, the formal proof invokes the
number-field theorem of \cite{Sun}, formalized as
\texttt{ER.numberFieldER}. It gives \eqref{bound} directly unless
\[
       F=P(u(X)+v(Y))\qquad\text{or}\qquad F=P(u(X)v(Y)).
\]
We give the remaining reduction explicitly. By the exclusions in
Theorem~\ref{diag} all three polynomials in either representation
are nonconstant. Restriction to a general horizontal or vertical
line gives
\(\deg P\max(\deg u,\deg v)\le d\). Passing through \(P\) loses at most
a factor of \(d\) in the image size.

For a sum, two affine summands give the first excluded form.
Two nonlinear summands are covered by \eqref{add}. In the remaining
case interchange the variables if necessary and write \(u(X)=aX+b\)
with \(a\ne0\). Subtracting \(b\) and dividing by \(a\) preserves
cardinality, so Section~\ref{sec:paths} applies with \(q=v/a\).
For a product, if each factor has a single distinct root then the
multiplicative constants are absorbed into \(P\), giving the second
excluded form. Otherwise apply \eqref{prod}. Taking the minimum of
the resulting constants gives \eqref{bound} uniformly. The separate
equivalences for the two exceptional families over \(K\) are proved
in \texttt{Solymosi/Forms.lean}.

\subsection{Counting and the separated cases}
The formal argument tests general type on each field generated by a
history with algebraically independent free coordinates. It uses the
actual field generated by the boundary values. This formulation allows
components to be treated separately. The uniformity argument of
\texttt{Solymosi/Uniform.lean} passes to an irreducible coefficient
locus along a generic subsequence and uses the network estimate of
\cite{Sun}. For \(X+q(Y)\) the two orientations may be interchanged
at successive gates since the two input sets coincide.

For products the formal proof keeps the original \(y\)-coordinates in
\(K\) and uses \(u(x)v(y)\) throughout. It applies the two eliminations
to the same layered graph as in Section~\ref{sec:product}. For distinct
roots \(\alpha,\beta\) of \(u\), the factor used in each slot of the
squared residue is
\[
              \frac{u(x)v'(y)}{(x-\alpha)(x-\beta)}.
\]
The orders of the \(v'(y)\) factors cancel those from the vertical
Jacobian along each chain, since the endpoint factors are units.
Conservation of the orders of \(u(x)\) and \(v(y)\) gives the same
two-pole conclusion as above. This argument requires no condition on
the field generated by \(v(B)\). The complete calculation is in
\texttt{Solymosi/ProductGT.lean} and its imports.

The proof of Proposition~\ref{example} uses \(D!\) as a common
denominator and chooses a subset of exactly \(D^4\) elements from
\(8D^2\) disjoint translates. It gives the explicit upper bound
\(65n^{7/4}\) for arbitrarily large \(n\). The Lean proofs of
\eqref{ruzsa} and its difference-set analogue use one square root
per element and hold over all number fields of the stated degree.

\end{document}